\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,hmargin=23mm,vmargin=25mm]{geometry}
\usepackage{lmodern,microtype,xcolor}
\usepackage{tikz}
\usepackage{hyperref}
\hypersetup{pdftitle={A six-spin obstruction to antiferromagnetic biclique maximization},pdfauthor={Matěj Kripner, Václav Rozhoň, Robert Šámal, Martin Šindelář, Adrián Zámečník},colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\homom}{hom}
\DeclareMathOperator{\tr}{tr}

\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\title{A six-spin obstruction to antiferromagnetic biclique maximization\thanks{This work was produced within the Bolzano project (\url{https://bolzano.app}), using AI systems for mathematical research and manuscript preparation. The listed authors contributed to the project and the preparation of this release. The manuscript received only limited human checking.}}
\author{Mat\v{e}j Kripner \qquad V\'aclav Rozho\v{n} \qquad Robert \v{S}\'amal\\[0.4em]
Martin \v{S}indel\'a\v{r} \qquad Adri\'an Z\'ame\v{c}n\'ik}
\date{}

\definecolor{BolzanoInk}{HTML}{24445C}
\hypersetup{colorlinks=true,linkcolor=BolzanoInk,citecolor=BolzanoInk,
  urlcolor=BolzanoInk,pdfauthor={Matěj Kripner, Václav Rozhoň, Robert Šámal, Martin Šindelář, Adrián Zámečník},pdflang={en-US}}
\let\BolzanoBibliography\thebibliography
\renewcommand{\thebibliography}[1]{\BolzanoBibliography{#1}\small\raggedright}
\begin{document}
\maketitle
\begin{abstract}
Sah, Sawhney, Stoner and Zhao conjectured that for every spin model whose
interaction matrix has exactly one positive eigenvalue, the partition
function of any graph is at most a product of biclique partition functions
determined by its edge degrees. We disprove this conjecture with a strictly positive six-spin model on a
triangle with three pendant edges; the violation persists on an open set of
nonsingular models. The mechanism is a negative mixed covariance trace at
vertices of degrees two, three and four: the triangle contributes a
favourable cubic term, whereas all biclique corrections start at fourth
order.
\end{abstract}

\section{Introduction}
\subsection{Background and the source problem}
The arrangement of edges influences the total weight of spin configurations,
even when the vertex degrees are fixed. Independent sets and proper
colorings suggest a common
extremal picture: after accounting for the degrees, complete bipartite
graphs can maximize the count. The antiferromagnetic
biclique-maximization conjecture proposes a spectral explanation for this
phenomenon. It asks whether allowing at most one positive eigenvalue in
the interaction matrix suffices for a universal upper bound. The
counterexample below shows that unequal degrees can obstruct this
principle, even on a graph with only six vertices.

A finite spin model is a symmetric matrix $H=(H(i,j))_{i,j\in I}$ with
nonnegative entries. For a finite simple graph $F$, its partition function is
\begin{equation}\label{eq:hom}
 \homom(F,H)=\sum_{\phi:V(F)\to I}\prod_{uv\in E(F)}H(\phi(u),\phi(v)).
\end{equation}
The counting measure on $I$ is used throughout. Loops in the interaction
matrix are permitted; the test graphs are loopless. For example,
$H=K_q$ counts proper $q$-colorings, while the two-spin matrix
$\left(\begin{smallmatrix}1&1\\1&0\end{smallmatrix}\right)$ counts
independent sets. Both have at most one positive eigenvalue: the spectrum
of $K_q$ is $q-1,-1,\ldots,-1$, while the two-spin matrix has negative
determinant. The following definition is due to Sah, Sawhney,
Stoner and Zhao.

\begin{definition}[{\cite[Section 1.4]{SSSZ}}]
A model is \emph{antiferromagnetic} if all eigenvalues other than the largest, counted with multiplicity, are nonpositive. It is \emph{biclique-maximizing} if, for every graph $G$ without isolated vertices,
\begin{equation}\label{eq:conjectured}
 \homom(G,H)\le \mathcal B(G,H):=
 \prod_{uv\in E(G)}\homom(K_{d_u,d_v},H)^{1/(d_ud_v)},
 \qquad d_v=\deg_G(v).
\end{equation}
\end{definition}
Here $K_{r,s}$ is the complete bipartite graph with class sizes $r,s$.
The factor indexed by $uv$ compares that edge with a biclique whose two
vertex degrees are $d_u,d_v$; its exponent divides by the number of
biclique edges. In a $d$-regular graph on $n$ vertices, the right-hand side
reduces to $\homom(K_{d,d},H)^{n/(2d)}$. For irregular graphs, the product
retains the two endpoint degrees of each edge.

\begin{conjecture}[{\cite[Conjecture 1.16]{SSSZ}}]\label{conj:af}
Every antiferromagnetic model is biclique-maximizing.
\end{conjecture}
The cited numbering is that of the journal version and arXiv v3; the
older arXiv v2 labels the same assertion Conjecture~1.15.
Lee and Seo~\cite[Section~1.2, (1.3)]{LS} explicitly restate its
arbitrary-graph formulation. Neither regularity of the test graph nor
equality of the row sums of $H$ is assumed.

\subsection{Main results}
The construction separates spectral antiferromagnetism from biclique
maximization on irregular graphs.
\begin{enumerate}
\item Theorem~\ref{thm:main} gives a fixed six-vertex graph and a
six-spin model violating \eqref{eq:conjectured} for every
$0<t\le1/2$. At $t=1/2$ all matrix entries are rational.
Corollary~\ref{cor:robust} gives an open set of counterexamples with
one positive and five strictly negative eigenvalues.
\item Lemma~\ref{lem:triangle} and Proposition~\ref{prop:comparison}
identify the degree-dependent mixed covariance trace responsible for the
violation and control all remaining terms by explicit estimates.
\end{enumerate}
The test graph is a triangle with zero, one and two pendant edges attached
at its three vertices, respectively. Its core degrees are $2,3,4$,
and the model has unequal row sums. The argument leaves the regular-graph
and equal-row-sum restrictions unresolved.

\subsection{Related work}
\emph{Homomorphism inequalities.} Partition functions of spin models are
homomorphism counts, and inequalities between them form a large area; see
Lov\'asz~\cite{Lovasz} for the general theory. The best-known lower bound is
Sidorenko's conjecture~\cite{Sidorenko}, which asserts that for bipartite
$F$ the homomorphism density $t(F,J)$ is at least $t(K_2,J)^{|E(F)|}$. The
inequality \eqref{eq:conjectured} is of the opposite, upper-bound type, and
in~\cite{SSSZ} it is accordingly called a reverse Sidorenko inequality.

\emph{Extremal regular graphs for spin models.} For independent sets, Kahn~\cite{Kahn} proved the upper bound on regular
bipartite graphs by an entropy argument. Zhao~\cite[Theorem~1.2]{Zhao}
then reduced the general regular case to the bipartite case.
Galvin and Tetali~\cite[Propositions~1.2 and 1.5]{GT} extended the
bipartite comparison to homomorphism counts and vertex-weighted models.
Sah, Sawhney, Stoner and Zhao~\cite[Theorems~1.2 and 1.5]{SSSZInd}
then proved the degree-product inequality for independent sets and the
hard-core partition function on irregular graphs.
Davies, Jenssen, Perkins and Roberts~\cite{DJPR} gave a different proof of
the regular hard-core bound via the occupancy fraction, which also yields
the corresponding result for matchings. The biclique is not a universal
maximizer: Cohen, Csikv\'ari, Perkins and Tetali~\cite{CCPT} showed that
for the Widom--Rowlinson model the maximizer among $d$-regular graphs is
instead the clique $K_{d+1}$. This model has two positive eigenvalues, which
motivates the spectral hypothesis in Conjecture~\ref{conj:af}.

Their reverse Sidorenko theorem~\cite[Theorems~1.9 and 1.12]{SSSZ}
establishes \eqref{eq:conjectured} for every triangle-free test graph and
arbitrary nonnegative models, with an even more general formulation
allowing different interactions on different edges. For semiproper
colorings, the triangle-free restriction can be removed
\cite[Theorem~1.7]{SSSZ}. Two-spin antiferromagnetic models also satisfy
the unrestricted bound~\cite[Corollary~1.15]{SSSZ}.
Thus a counterexample must exploit more than the presence of a triangle
alone: triangles already cause no difficulty for these particular models.

One route to upper bounds compares a graph with its bipartite double
cover $G\times K_2$: each vertex has two copies, and each edge $uv$
gives edges $(u,0)(v,1)$ and $(v,0)(u,1)$ between the two layers.
Zhao's swapping method~\cite[Proposition~4.4]{Swap}
proves $\homom(G,H)^2\le\homom(G\times K_2,H)$ for suitable target
models. Lee, Oh and Seo~\cite[Theorem~1.6]{LOS} prove this comparison
for every antiferromagnetic target when the test graph is obtained by
replacing vertices of a bipartite graph by cliques, with all edges between
two cliques precisely when their base vertices are adjacent. In particular, this
settles the comparison for complete test graphs. Their method uses the
Lorentzian polynomial theory of Br\"and\'en and Huh~\cite{BH}, and
their Conjecture~1.5 states the regular-graph
restriction of the antiferromagnetic extremal problem.
The irregular counterexample here does not decide that restriction.

The lower-bound side of this theory has a different answer.
Lee and Seo~\cite[Theorems~1.1--1.2]{LS} prove that antiferromagnetic
models are clique-minimizing, including a strengthening with a separate
fugacity vector at every vertex. Their homogeneous inequality is
\[
 \homom(G,H)\ge
 \prod_{v\in V(G)}\homom(K_{d_v+1},H)^{1/(d_v+1)}.
\]
Thus the spectral condition gives the clique lower bound, while the
biclique upper bound fails in the generality of Conjecture~\ref{conj:af}.

There is also a distinct recent development concerning the original
Sidorenko lower bound. The September 2026 preprint of OpenAI
\cite[Theorem~1.1]{OpenAI} reports a bipartite graph $F$ on 35 vertices
and 66 edges and a simple graph $J$ with
$t(F,J)<t(K_2,J)^{66}$, where
$t(F,J)=\homom(F,J)/|V(J)|^{|V(F)|}$.
That comparison is with the edge density of the target. The present
comparison is the degree-dependent biclique upper bound
\eqref{eq:conjectured} under a spectral assumption on the target model.
The two counterexamples address different inequalities.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.85,vertex/.style={circle,fill=black,inner sep=2.2pt},
  every label/.style={font=\small}]
\node[vertex,label=above:{$v_2$}] (a) at (0,1.2) {};
\node[vertex,label=above left:{$v_3$}] (b) at (-1,-0.5) {};
\node[vertex,label=below:{$v_4$}] (c) at (1,-0.5) {};
\node[vertex] (d) at (-2.2,-1.05) {};
\node[vertex] (e) at (2.2,-1.05) {};
\node[vertex] (f) at (2.2,0.6) {};
\draw[thick] (a)--(b)--(c)--(a);
\draw (b)--(d) (c)--(e) (c)--(f);
\end{tikzpicture}
\caption{Pendant edges give the triangle vertices degrees $2,3,4$.
They change the spin laws even though their own selected-edge terms
vanish in the centered expansion.}
\label{fig:witness}
\end{figure}

\subsection{Why unequal degrees create the obstruction}
The proof of \cite[Proposition~1.10]{SSSZ} already compares a cubic triangle
correction with fourth-order biclique errors. It uses the two-spin
interaction $J_2+2\varepsilon I_2$, where $J_2$ is the all-ones matrix.
For $\varepsilon>0$ its eigenvalues are $2+2\varepsilon$ and
$2\varepsilon$, so that example has two positive eigenvalues.
The issue here is to obtain the favorable cubic sign while retaining the
antiferromagnetic spectral condition.

Begin with a positive rank-one interaction $H_0(i,j)=a_i a_j$.
Its partition function factors into one sum at each vertex, and
\eqref{eq:conjectured} holds with equality. Subtracting $tC$, where $C$ is a positive semidefinite Gram matrix
and $Ca=0$, preserves exactly one positive eigenvalue for $t>0$. The perturbed interaction has the form
\[
 H_t(i,j)=a_i a_j(1-t\langle x_i,x_j\rangle).
\]
After the rank-one factors are removed, the spins at a vertex of degree
$d$ have probabilities proportional to $a_i^d$. Pairing each vector with
its negative and giving both signs the same $a_i$ centers every one of
these degree-dependent laws.

Expand the normalized partition function by selecting some interaction
edges. Any selection with a leaf has zero expectation, since the spin
vector at that leaf occurs linearly and is centered. In the chosen graph,
the only surviving nonempty selection is the triangle. If $\Sigma_d$ is
the covariance matrix under the degree-$d$ law, its contribution is
\[
 -t^3\tr(\Sigma_2\Sigma_3\Sigma_4).
\]
Each covariance matrix is positive semidefinite, but the trace of their
ordered triple product can be negative. The explicit parameters in
\eqref{eq:parameters} arrange exactly this sign. In contrast, every
nonempty surviving selection in a biclique contains at least four edges,
so its correction begins at order $t^4$. The positive cubic term therefore
wins for small $t$; the estimates below prove that it wins on the entire
stated interval.

This explains the role of the pendant edges. Their selected-edge
contributions vanish, but their effect on the original vertex degrees
remains in the three covariance laws. If all three degrees were the same,
the cubic trace would instead be $\tr(\Sigma_d^3)\ge0$.
Irregularity changes the sign available to the first nonzero term.
The strict gap is quantitatively small; its proof uses exact rational
arithmetic and an all-orders bound, rather than a floating-point comparison.

\section{The construction}
Let $G$ have vertices $v_2,v_3,v_4,\ell_1,\ell_2,\ell_3$ and edges
\begin{equation}\label{eq:graph}
 v_2v_3,\quad v_3v_4,\quad v_4v_2,\quad
 v_3\ell_1,\quad v_4\ell_2,\quad v_4\ell_3.
\end{equation}
Thus the subscript of each $v_d$ is its degree, and the three $\ell_j$ have degree one. Set
\begin{equation}\label{eq:parameters}
 (a_1,a_2,a_3)=(1,256,65536),\qquad
 b_1=(1,0),\quad b_2=\tfrac14(1,1),\quad
 b_3=\tfrac1{256}(-1,2).
\end{equation}
The spin set is $I=\{1,2,3\}\times\{-1,1\}$. For $t>0$ define
\begin{equation}\label{eq:model}
 H_t((r,\epsilon),(s,\eta))=a_ra_s-t\epsilon\eta\langle b_r,b_s\rangle.
\end{equation}

\begin{theorem}\label{thm:main}
For every $0<t\le 1/2$, the matrix $H_t$ is strictly positive entrywise and has exactly one positive eigenvalue. Nevertheless,
\[
 \homom(G,H_t)>\mathcal B(G,H_t).
\]
In particular, $H_{1/2}$ is a rational counterexample to Conjecture~\ref{conj:af}.
\end{theorem}

\begin{lemma}\label{lem:spectrum}
The models in Theorem~\ref{thm:main} have the asserted positivity and inertia. Their row sums are unequal.
\end{lemma}
\begin{proof}
Let $\boldsymbol a\in\R^I$ have coordinates $a_{(r,\epsilon)}=a_r$, and let $C$ be the Gram matrix of the six vectors $\epsilon b_r$. Then
\[
 H_t=\boldsymbol a\boldsymbol a^{\mathsf T}-tC,
 \qquad C\succeq0.
\]
For each $r$, the two signs cancel in $\sum_{r,\epsilon}a_r\epsilon b_r$, so $C\boldsymbol a=0$. Consequently $\boldsymbol a$ is an eigenvector of $H_t$ with positive eigenvalue $\|\boldsymbol a\|^2$. The orthogonal complement of $\boldsymbol a$ is preserved by $C$; on that complement $H_t=-tC$ is negative semidefinite. There can therefore be no second positive eigenvalue.

For $i=(r,\epsilon)$ put $x_i=\epsilon b_r/a_r$. The three possible norms are
\[
 1,\qquad \frac{\sqrt2}{2^{10}},\qquad
 \frac{\sqrt5}{2^{24}}.
\]
Each is at most one. Equation~\eqref{eq:model} becomes
\begin{equation}\label{eq:factor}
 H_t(i,j)=\boldsymbol a_i\boldsymbol a_j(1-t\langle x_i,x_j\rangle)
 \ge(1-t)\boldsymbol a_i\boldsymbol a_j>0.
\end{equation}
Sign cancellation also gives $C\boldsymbol1=0$. Thus
$H_t\boldsymbol1=(\sum_i\boldsymbol a_i)\boldsymbol a$, whose coordinates are unequal.
\end{proof}

\begin{remark}\label{rem:mixed}
The sign mechanism can already be seen with rank-one matrices. For $u=(1,0)$, $v=(1,1)$, and $w=(-1,2)$, let $U=uu^{\mathsf T}$, $V=vv^{\mathsf T}$, and $W=ww^{\mathsf T}$. Each is positive semidefinite, whereas
\[
 \tr(UVW)=\langle u,v\rangle\langle v,w\rangle\langle w,u\rangle
 =1\cdot1\cdot(-1)=-1.
\]
The vectors in \eqref{eq:parameters} use these same three directions. The unequal values of $a_r$ make their relative contributions depend on the degree. The next section makes this dependence explicit and checks the resulting mixed trace exactly.
\end{remark}

\section{A centered expansion with degree-dependent laws}
For integers $d\ge1$ define
\begin{equation}\label{eq:degree-law}
 s_d=\sum_{i\in I}\boldsymbol a_i^d=2(1+256^d+65536^d),
 \qquad \mu_d(i)=\frac{\boldsymbol a_i^d}{s_d}.
\end{equation}
The two signs of each spin have the same probability and opposite $x_i$, hence $\E_{\mu_d}x=0$. If $F$ has no isolated vertices, write
\begin{equation}\label{eq:normalized}
 Z_F(t)=\frac{\homom(F,H_t)}{\prod_{v\in V(F)}s_{\deg_F(v)}}.
\end{equation}

\begin{lemma}\label{lem:expansion}
Take independent spins $X_v$ with laws $\mu_{\deg_F(v)}$. Then
\begin{align}
 Z_F(t)&=\E\prod_{uv\in E(F)}(1-t\langle x_{X_u},x_{X_v}\rangle)
       =\sum_{A\subseteq E(F)}(-t)^{|A|}\tau_F(A),\label{eq:expand}\\
 \tau_F(A)&=\E\prod_{uv\in A}\langle x_{X_u},x_{X_v}\rangle.\nonumber
\end{align}
If $A$ has a vertex of selected degree one, then $\tau_F(A)=0$.
\end{lemma}
\begin{proof}
Factor \eqref{eq:factor} in every edge of \eqref{eq:hom}. A spin at a vertex of degree $d$ acquires a factor $\boldsymbol a_i^d$, whose sum over spins is $s_d$. Division by those sums yields the expectation in \eqref{eq:expand}; expansion of its finite product gives the second expression. If a vertex belongs to exactly one edge of $A$, condition on every other spin. The product is linear in the vector at that vertex and has conditional expectation zero. Its law remains $\mu_{\deg_F(v)}$, determined by the original graph, not by $A$.
\end{proof}

\begin{lemma}\label{lem:triangle}
Let $\Sigma_d=\E_{\mu_d}(xx^{\mathsf T})$. For the graph in \eqref{eq:graph},
\begin{equation}\label{eq:triangle}
 Z_G(t)=1-t^3\tr(\Sigma_2\Sigma_3\Sigma_4)=1+\kappa t^3,
 \qquad 2^{-129}<\kappa\le1.
\end{equation}
\end{lemma}
\begin{proof}
An edge set containing a pendant edge has a selected leaf. A nonempty proper subset of the triangle also has a selected leaf. By Lemma~\ref{lem:expansion}, the only nonconstant contribution is therefore the whole triangle. For deterministic vectors $x,y,z$,
\[
 \langle x,y\rangle\langle y,z\rangle\langle z,x\rangle
 =\tr(xx^{\mathsf T}yy^{\mathsf T}zz^{\mathsf T}).
\]
Independence gives the first equality in \eqref{eq:triangle}.

To evaluate its sign, let
\[
 T_d=\sum_{r=1}^3a_r^{d-2}b_rb_r^{\mathsf T}.
\]
The two equally weighted signs in \eqref{eq:degree-law} give $\Sigma_d=2T_d/s_d$. With
$U=(1,0)(1,0)^{\mathsf T}$,
$V=(1,1)(1,1)^{\mathsf T}$, and
$W=(-1,2)(-1,2)^{\mathsf T}$, the parameters imply
\[
 T_2=U+\frac{V}{16}+\frac{W}{65536},\quad
 T_3=U+16V+W,\quad T_4=U+4096V+65536W.
\]
Equivalently,
\begin{equation}\label{eq:matrices}
 T_2=\frac1{65536}\begin{pmatrix}69633&4094\\4094&4100\end{pmatrix},\quad
 T_3=\begin{pmatrix}18&14\\14&20\end{pmatrix},\quad
 T_4=\begin{pmatrix}69633&-126976\\-126976&266240\end{pmatrix}.
\end{equation}
The product of the numerator matrix of $T_2$ with $T_3$ is
$\left(\begin{smallmatrix}1310710&1056742\\131092&139316\end{smallmatrix}\right)$.
Consequently
\begin{align*}
 \tr(T_2T_3T_4)
 &=\frac{1310710\cdot69633-(1056742+131092)\cdot126976
              +139316\cdot266240}{65536}\\
 &=-\frac{22466248714}{65536}<0.
\end{align*}
Thus $\kappa=-8\tr(T_2T_3T_4)/(s_2s_3s_4)$ is positive.

For $d\ge1$, the inequality $1+2^{8d}<2^{16d}$ yields
\begin{equation}\label{eq:s-bounds}
 2^{16d+1}<s_d<2^{16d+2}.
\end{equation}
Since $22466248714>2^{34}$, the absolute trace exceeds $2^{18}$. Hence
\[
 \kappa>\frac{8\cdot2^{18}}{2^{34}2^{50}2^{66}}=2^{-129}.
\]
The triangle contraction is an expectation of a product of three inner products of vectors of norm at most one. Its absolute value is at most one, proving $\kappa\le1$.
\end{proof}

\section{Comparison with the bicliques}
The normalization in \eqref{eq:normalized} respects the degree-weighted comparison exactly. Indeed,
\[
 \homom(K_{r,s},H_t)=s_s^r s_r^s Z_{K_{r,s}}(t).
\]
For each edge $uv$ in the comparison product, its rank-one factor after taking the $1/(d_ud_v)$ power is $s_{d_u}^{1/d_u}s_{d_v}^{1/d_v}$. Each vertex occurs in exactly its degree many such factors. Therefore
\begin{equation}\label{eq:cancel}
 \prod_{uv\in E(G)}(s_{d_v}^{d_u}s_{d_u}^{d_v})^{1/(d_ud_v)}
 =\prod_{v\in V(G)}s_{d_v}.
\end{equation}
Moreover $Z_{K_{1,d}}(t)=1$: every nonempty edge set of a star has a selected leaf. Thus \eqref{eq:conjectured}, for the present graph, is equivalent to $Z_G(t)\le Q(t)$, where
\begin{equation}\label{eq:Q}
 Q(t)=Z_{K_{2,3}}(t)^{1/6}Z_{K_{2,4}}(t)^{1/8}Z_{K_{3,4}}(t)^{1/12}.
\end{equation}

\begin{lemma}\label{lem:bipartite}
Put $\rho_d=\E_{\mu_d}\|x\|^2=\tr(\Sigma_d)$. For $r,s\ge1$ and $0\le t\le1$,
\begin{equation}\label{eq:biclique-error}
 |Z_{K_{r,s}}(t)-1|\le 2^{rs}t^4\rho_r^2\rho_s^2.
\end{equation}
For $0\le t\le1/2$, this also bounds $\log Z_{K_{r,s}}(t)$ from above.
\end{lemma}
\begin{proof}
Here $0\le\rho_d\le1$. By Lemma~\ref{lem:expansion}, a nonempty contributing edge set $A$ has all incident vertices of selected degree at least two. Simplicity and bipartiteness force at least two incident vertices in each class and at least four selected edges. Independence and Cauchy--Schwarz give
\[
 |\tau_{K_{r,s}}(A)|\le
 \prod_{v\in V(A)}\E\|x_{X_v}\|^{\deg_A(v)}.
\]
For each integer $j\ge2$, the bound $\|x\|\le1$ implies
$\E_{\mu_d}\|x\|^j\le\rho_d$. The original vertex laws on the two classes are $\mu_s$ and $\mu_r$. There are at least two factors of each kind, so the last display is at most $\rho_r^2\rho_s^2$. There are at most $2^{rs}$ edge subsets, and $t^{|A|}\le t^4$. Summing absolute values proves \eqref{eq:biclique-error}.

When $t\le1/2$, every edge weight is positive by Lemma~\ref{lem:spectrum}, so $Z_{K_{r,s}}(t)>0$. The inequality $\log z\le z-1$ for $z>0$ converts \eqref{eq:biclique-error} into the asserted logarithmic upper bound.
\end{proof}

\begin{proposition}\label{prop:comparison}
For $0<t\le1/2$,
\begin{equation}\label{eq:gap}
 \log Z_G(t)-\log Q(t)>255\cdot2^{-138}t^3>0.
\end{equation}
\end{proposition}
\begin{proof}
From \eqref{eq:matrices},
\[
 \tr T_2=73733/65536<2,\qquad
 \tr T_3=38<2^6,\qquad
 \tr T_4=335873<2^{19}.
\]
Together with \eqref{eq:s-bounds} and $\rho_d=2\tr T_d/s_d$, these yield
\[
 \rho_2<2^{-31},\qquad\rho_3<2^{-42},\qquad\rho_4<2^{-45}.
\]
For each of the three pairs in \eqref{eq:Q}, it follows that
$\rho_r^2\rho_s^2<2^{-146}$. Applying Lemma~\ref{lem:bipartite} to the three factors gives
\begin{align*}
 \log Q(t)&\le
 \left(\frac{2^6}{6}+\frac{2^8}{8}+\frac{2^{12}}{12}\right)2^{-146}t^4\\
 &=384\cdot2^{-146}t^4<2^{-137}t^4\le2^{-138}t^3.
\end{align*}
For $0\le y\le1$, integration of $1/(1+s)\ge1/2$ on $[0,y]$ proves $\log(1+y)\ge y/2$. Lemma~\ref{lem:triangle} gives $0<\kappa t^3\le1$, hence
\[
 \log Z_G(t)=\log(1+\kappa t^3)\ge\kappa t^3/2>2^{-130}t^3.
\]
Subtracting proves \eqref{eq:gap}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Lemma~\ref{lem:spectrum} gives the matrix properties. The strict inequality $Z_G(t)>Q(t)$ follows from Proposition~\ref{prop:comparison}. Restoring the positive factors in \eqref{eq:cancel} proves the strict reversal of the conjectured inequality. All parameters in \eqref{eq:parameters} are rational. Hence the matrix at $t=1/2$ is rational as well.
\end{proof}

\begin{corollary}\label{cor:robust}
There is a nonempty open set of strictly positive symmetric six-spin models, each with one positive and five strictly negative eigenvalues, that violate \eqref{eq:conjectured} for $G$.
\end{corollary}
\begin{proof}
Fix $t=1/2$ and consider $H_t-\delta I$. Its eigenvalues are those of $H_t$ minus $\delta$. For positive $\delta$ smaller than the positive eigenvalue of $H_t$, it has one positive and five strictly negative eigenvalues. For $\delta<\min_i H_t(i,i)$, all entries remain positive. Every partition function in \eqref{eq:conjectured} is a polynomial in the entries of the model. On the strictly positive matrices, its positive fractional powers are continuous. Since Theorem~\ref{thm:main} gives a strict inequality at $\delta=0$, that inequality persists for all sufficiently small positive $\delta$. Choose one such $\delta$. Entrywise positivity, the strict eigenvalue signs, and the strict partition-function inequality all persist in a sufficiently small neighborhood in the space of symmetric matrices. This neighborhood proves the assertion.
\end{proof}

\begin{remark}[Normalization]
The sizes of the entries cause no mismatch with bounded-kernel conventions. Multiplication of a model by $c>0$ multiplies $\homom(G,H)$ by $c^{|E(G)|}$. Each factor indexed by an edge on the right of \eqref{eq:conjectured} acquires one factor $c$, so the same power occurs there. Choosing $c$ small enough gives entries strictly between zero and one and preserves both the violation and the eigenvalue signs. Replacing counting measure on the six spins by uniform probability measure also preserves the comparison: its factors are $6^{-|V(G)|}$ on the left and
\[
 6^{-\sum_{uv\in E(G)}(1/d_u+1/d_v)}=6^{-|V(G)|}
\]
on the right. Thus the example applies equally in the graphon normalization of \cite{SSSZ}.
\end{remark}

\section{Concluding remarks}
Corollary~\ref{cor:robust} shows that the violation is not confined to singular interaction matrices. The normalized gap is small. It persists throughout the stated interval of positive perturbation parameters because the spectral condition does not control mixed-degree triangle contractions. Positivity of the individual covariance matrices does not force positivity of the trace of their ordered triple product. If two of the matrices coincide, cyclicity of trace reduces the expression to $\tr(AB^2)=\tr(BAB)\ge0$ for positive-semidefinite $A,B$. Thus three distinct degree laws are needed for this cubic mechanism. The degrees $2,3,4$ are the smallest pairwise distinct degrees available on a triangle. This observation explains the choice of graph; it does not establish the conjecture for regular graphs or graphs of maximum degree three.

The test graph has a triangle. It therefore lies outside the triangle-free setting in which \cite{SSSZ} proves the biclique inequality for arbitrary models. The example leaves both that theorem and the clique-minimization theorem of \cite{LS} intact. It answers the unrestricted antiferromagnetic conjecture by showing that an additional hypothesis, beyond the number of positive eigenvalues, would be necessary.

\end{document}